\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\End}{\operatorname{End}}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\std}{\mathrm{std}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\der}{\mathrm{der}}

\title[Tate classes in prime dimension]{Tate classes on simple abelian varieties of prime dimension in positive characteristic}
\author{Sihan Chen}
\email{3565586261@qq.com}
\date{26 November 2026}

\begin{document}
\begin{abstract}
Let \(A\) be a geometrically simple abelian variety of odd prime
dimension over a finitely generated field of characteristic \(p>0\),
and assume that \(A\) is nonconstant up to isogeny. For every
\(\ell\ne p\), its rational Tate classes are generated by divisors,
with a possible exception in dimension seven for definite
quaternionic multiplication and \(G_2\) monodromy. In specified
endomorphism cases the result holds on every self-power. The proof
recognizes one-dimensional tensor directions from the multiplicities
in a Frobenius weight polytope. This identifies a Frobenius-stable
adjoint subisocrystal and allows its Newton slopes to rule out
certain tensor product representations.
\end{abstract}
\maketitle

\noindent
Given the limited scope of our literature search, readers who
find substantial overlap with their own papers are invited to
contact the author promptly.

\section{Statement}

Let \(K\) be finitely generated of characteristic \(p>0\), and
write \(\Gamma_K=\Gal(\overline K/K)\).
An abelian variety over \(K\) is \emph{constant up to isogeny} if
it is isogenous over \(\overline K\) to one defined over a finite
field. By the theorem of Grothendieck this is equivalent to
having sufficiently many complex multiplications
\cite[Theorem~1.1]{oort}.
For \(\ell\ne p\) put
\(V_\ell=H^1_{\et}(A_{\overline K},\Q_\ell)\), and write \(G_\ell\)
for its arithmetic monodromy group. Write \(\mu\) for the
similitude character on \(V_\ell\), whose representation is
\(\Q_\ell(-1)\). A Tate class on \(A^n\) of codimension \(r\)
is a class in \(H^{2r}_{\et}(A^n_{\overline K},\Q_\ell(r))\)
fixed by an open subgroup of \(\Gamma_K\). Divisor classes on
\(A^n_{\overline K}\) have this property.

\begin{theorem}\label{thm:prime}
Let \(A/K\) be geometrically simple of odd prime dimension \(g\),
and suppose that it is not constant up to isogeny. Every Tate
class on \(A\) is a linear combination of products of divisor
classes, for every \(\ell\ne p\), except possibly when \(g=7\),
the geometric endomorphism algebra is definite quaternionic, and
the derived group of \(G_\ell^\circ\) over \(\overline{\Q}_\ell\)
is \(G_2\) on two copies of its vector representation. If \(g\ne7\),
the same holds on every power of \(A\) when its geometric
endomorphism algebra is \(\Q\), a totally real field, a definite
quaternion algebra, or an imaginary quadratic field in which
\(p\) splits. In dimension seven the assertion on powers also
holds in the real and split imaginary multiplication cases, for
\(\Sp_{14}\) on its standard representation, and for
\(\SO_7\) on two copies of its vector representation.
\end{theorem}

\subsection{Relation to prior work}

Tankeev proved the number-field result in prime dimension
\cite{tankeev} and divisor generation for absolutely simple
abelian varieties of prime dimension over finite fields
\cite[Theorem~1.2]{tankeevfinite}. The finite-field consequence of
the CM Hodge theorem applies to arbitrary abelian varieties and
their powers \cite[Corollary~8.3]{oaicm}. For ordinary geometrically
simple abelian varieties in positive characteristic, Jiang's
prime-dimensional monodromy theorem \cite[Theorem~5.3]{jiang}
and the characteristic-zero divisor-generation result for odd
prime dimension \cite{ribet,milne} give divisor generation on all
powers. For threefolds, the divisor case and hard Lefschetz already
give divisor generation on \(A\) itself. Broe and Jiang also
determine the monodromy of non-CM threefolds and treat their powers
outside the exotic type IV case \cite[Theorem~9.4]{bj}.
The method here treats the nonordinary case in odd prime dimension,
including the definite quaternionic case, with the qualifications
in Theorem~\ref{thm:prime}.

\subsection{Comparison with Sun's approach}

Sun proposes a proof of the rational Tate conjecture in positive
characteristic \cite[Theorem~5.7]{sun}. We would welcome
clarification of one step in the passage from Proposition~3.12
to Theorem~3.14 of version~1. The mod-\(\ell\) calculation
gives the comparison after \(\ell\)-completion. The comparison
used in Theorem~3.14 is
\[
 \Sigma^\infty_{\mathrm{tr}}\bigl(\varprojlim_m \mathbb Z/\ell^m\bigr)
       \longrightarrow
 \varprojlim_m \Sigma^\infty_{\mathrm{tr}}(\mathbb Z/\ell^m).
\]
Since the target is already \(\ell\)-complete, it would suffice
to show that the source is \(\ell\)-complete in the stable
category of \'etale motives. This would justify the comparison
and give the finite-field Tate--Beilinson statement by Kahn's
effectivity criterion \cite[Corollary~9.8.4]{kahn}. That statement
also gives the weak semisimplicity needed in Ambrosi's extension
theorem \cite[Theorem~1.2.1 and Section~1.2.2]{ambrosi},
completing the proposed proof of the rational Tate conjecture
over finitely generated fields of positive characteristic.

\begin{itemize}
\item Sun treats \(\ell\)-adic realization as a completion of
the category of \'etale motives and uses the Dwyer--Greenlees
equivalence to study the effectivity of the image of
\(\mathbb Z_\ell\) under the right adjoint. Here we compare
\'etale and crystalline monodromy for abelian schemes.
The Frobenius weight polytope and Newton slopes constrain
the derived group, and invariant theory then describes the
Tate classes.
\item Sun's proposed theorem would give cycle-class surjectivity
in every codimension for smooth projective varieties over
finitely generated fields of positive characteristic. Within
the range of Theorem~\ref{thm:prime}, we obtain the stronger
conclusion that the Tate classes are generated by products of
divisors, including on the self-powers specified there.
Section~\ref{sec:prime} also classifies the possible connected
derived monodromy representations. For instance, the derived
monodromy is \(\Sp_{2g}\) on its standard representation
when the geometric endomorphism algebra is \(\Q\) and \(g\ne7\).
\end{itemize}

The calculation in Section~\ref{sec:invariants} illustrates the
difference for self-powers. With imaginary quadratic
multiplication and \(p\) nonsplit, it exhibits a determinant
Tate class on \(A^2\) outside the algebra generated by
divisors. Sun's proposed theorem would give algebraicity for
this class as well.

\subsection{Reduction to connected monodromy}

Fix \(\ell\ne p\). Passing to a finite extension of \(K\), we may
assume that all geometric endomorphisms are defined over \(K\)
and that \(G_\ell\) is connected. Indeed, the geometric Tate
ring is computed by \(G_\ell^\circ\)-invariants, since the
Zariski closure of the image of any open subgroup contains
this component. The Tate isogeny and semisimplicity
theorems give a reductive \(G_\ell\) with commutant
\[
 \End_{G_\ell}(V_\ell)\simeq
 \End^0(A_{\overline K})\otimes_{\Q}\Q_\ell .
\]
Here the action on \(H^1\) is contravariant, and the Rosati
involution identifies the opposite endomorphism algebra with
the endomorphism algebra. We use Tate's theorem and its
extensions by Zarhin and Mori, including characteristic two
\cite[Introduction]{bj}. We spread \(A\), a polarization, and
the endomorphisms to an abelian scheme over a smooth
geometrically connected variety \(X\) over a finite field.
If a Tate class is fixed by \(\Gamma_K\), divisor generation
over \(\overline K\) gives an algebraic cycle over a finite
extension, which descends with rational coefficients by
normalized push-forward. This also gives descent for purely
inseparable finite extensions.

\section{A Frobenius test for tensor factors}\label{sec:polytope}

Write \(\F_q\) for the field of constants of \(X\), with
\(q=p^a\). The first relative overconvergent crystalline and
\(\ell\)-adic cohomologies form a compatible system, with
the \(q\)-power Frobenius structure on the crystalline object
and suitable coefficient fields \cite[Section~3.2]{bj}.
For the semisimplicity required in the comparison, one can
take the associated graded of the successive socles in the
category with \(q\)-power Frobenius. The socle filtration is
functorial and is carried to the socle filtration under absolute
Frobenius pullback. Its associated graded therefore still carries
absolute Frobenius and the geometric endomorphisms defined over
\(K\). At a closed fiber, this operation preserves the Frobenius
characteristic polynomials and the multiplicities of the Newton
slopes. Below the crystalline coefficient object can be taken in
this form. D'Addezio's theorems identify the connected groups with
their tautological representations after scalar extension and
provide a Zariski-dense set of closed points where the Frobenius
tori are maximal in both realizations
\cite[Theorems~1.2.1 and~1.2.2]{dad}.

\begin{lemma}\label{lem:absfrob}
Let \(x\) be a closed point in this set, let \(k_x\) be its
residue field, and put \(K_x=W(k_x)[1/p]\) and
\(f_x=[k_x:\F_p]\). Write \(\varphi_x\) for the absolute
\(\sigma\)-semilinear Frobenius on the crystalline fiber \(M_x\)
over \(K_x\), and \(P_x=\varphi_x^{f_x}\) for its linear
Frobenius. Let \(G_{p,x}\) be the arithmetic group of the
coefficient object evaluated at \(x\).
\begin{enumerate}
\item Conjugation by \(\varphi_x\) acts semilinearly on
\(G_{p,x}\) and preserves the Frobenius torus
\(T_x=(\overline{\langle P_x\rangle}^{\,\mathrm{Zar}})^\circ\).
Its action on \(\End_{K_x}(M_x)\) makes
\(\Lie(G_{p,x}^{\circ,\der})\) a rational subisocrystal.
\item A simple ideal of the split derived Lie algebra which is
selected by its root line in a way intrinsic to the weight multiset
of \(T_x\) descends to \(K_x\) and is stable under this Frobenius.
\item On such a subisocrystal each slope of the form \(u/v\)
in lowest terms has multiplicity divisible by \(v\).
\end{enumerate}
\end{lemma}

\begin{proof}
The closed-point fiber functor on the category with \(q\)-power
Frobenius takes values over \(K_x\). Pullback by the absolute
Frobenius of \(X\) commutes with the \(q\)-power Frobenius and
preserves the tensor category generated by the coefficient
object, since that object carries the compatible absolute
Frobenius isomorphism. At the fiber this pullback is scalar
twist by \(\sigma\). The isomorphism on the generator identifies
the twisted fiber functor with the original one by \(\varphi_x\).
This gives the conjugation action on its Tannakian group
\cite[Sections~3.1 and~3.4]{bj}. The operator \(P_x\) is a
linear tensor automorphism of the fiber functor. It is
semisimple, as its action on first cohomology comes from the
semisimple Frobenius endomorphism of \(A_x\). The commutation
\(\varphi_xP_x=P_x\varphi_x\) gives stability of \(T_x\).
The derived Lie algebra is preserved under conjugation.

After splitting \(T_x\), both coefficient-field Galois
automorphisms and a semilinear lift of \(\varphi_x\) permute
the weights and the root spaces. For a simple ideal selected
as in (2), the unique ideal generated by the root spaces on
the distinguished line is preserved by both actions.
Galois descent and stability under \(\varphi_x\) give the
assertion over \(K_x\).

For (3), extend scalars to the Witt fraction field of an
algebraic closure of \(k_x\). A simple Dieudonn\'e--Manin
isocrystal of slope \(u/v\) has rank \(v\), giving the
divisibility \cite[Section~1.2]{katz}. Slopes are obtained from
the eigenvalues of \(P_x\) by dividing the \(p\)-adic
valuation by \(f_x\). This applies also to its conjugation
action on the adjoint subisocrystals.
\end{proof}

\begin{lemma}\label{lem:frobtori}
At a closed point with maximal Frobenius torus, identify the
rational character space of that torus with the rational span
of its Frobenius eigenvalues, written additively modulo roots of
unity. The Galois group of the splitting field of the Frobenius
polynomial preserves the weight multiset. If the slope functional
at one place over \(p\) vanishes on a Galois-invariant subspace
of the span of the weight differences, that subspace is zero.
\end{lemma}

\begin{proof}
Choose a positive power \(P_x^N\) of Frobenius which generates a
Zariski-dense subgroup of the torus. Evaluation at \(P_x^N\),
followed by division by \(N\) in the rationalized multiplicative
group, identifies each weight with the class of its Frobenius
eigenvalue modulo roots of unity. If a character evaluates to a
root of unity, a power of that character is trivial on the torus.
Faithfulness implies that the weights generate the character
lattice. The common Frobenius polynomial thus gives the same
identification in both realizations.

For a place \(v\) over \(p\), normalize \(v(p)=1\) and use the
slope functional \(v/f_x\) on the algebraic eigenvalues.
Galois invariance transports vanishing at the selected place to
every place over \(p\). An integral multiple of any element of the
span of weight differences is represented by a product of ratios
of Weil eigenvalues. These ratios are units away from \(p\) and
have complex absolute value one in every embedding. If the
product has valuation zero at every place over \(p\), Kronecker's
theorem makes it a root of unity. Injectivity gives the claimed
vanishing of the subspace.
\end{proof}

\begin{lemma}\label{lem:cartesian}
Suppose a centered multiset of weights is a Cartesian product
of \(m+1\) equally spaced points on a line and a multiset of
total multiplicity \(n\) in a complementary hyperplane. Each
of the \(m+1\) points has multiplicity one in the line factor.
If \(m+1\) does not divide \(n\), every linear automorphism
of the multiset preserves the line and the complementary
hyperplane in the span of the weight differences.
\end{lemma}

\begin{proof}
An automorphism of the multiset takes the interval direction
to an edge direction of the product convex hull. If this new
direction lies in the complementary hyperplane, every fiber
parallel to it is contained in a slice of constant original
interval coordinate. Each such fiber is the image of an
original fiber, so consists of \(m+1\) points of equal
multiplicity. The total multiplicity of a slice is then
divisible by \(m+1\), whereas that total is \(n\). Thus the
interval direction is preserved. The complementary hyperplane
is spanned by differences between the midpoints of parallel
fibers, so it is preserved as well.
\end{proof}

\begin{proposition}\label{prop:a1}
Suppose \(\End^0(A_{\overline K})=\Q\), and the representation of
the simply connected cover of the derived monodromy is
\(\Sym^m\std_2\otimes W\), where the first factor belongs to an
\(A_1\)-ideal and \(m\geq1\). Assume the centered weight multiset
recognizes the \(A_1\) interval direction and its complement,
in the sense of Lemma~\ref{lem:cartesian}. If \(m=1\), assume
\(W\) is nontrivial. Then this representation does not occur.
\end{proposition}

\begin{proof}
The connected center acts by scalars, with square \(\mu\), by
the commutant and the polarization. Center the weights by
subtracting \(\mu/2\) in the rational character space. This
is the barycenter of the weight multiset. Choose a common
maximal Frobenius torus and its crystalline realization. The
interval direction is the line of the two \(A_1\) roots. By
hypothesis it is intrinsic to the weights, so
Lemma~\ref{lem:absfrob} realizes the corresponding
three-dimensional Lie ideal as a rational subisocrystal of
\(\End_{K_x}(M_x)\). If the first torus coordinate has absolute
slope \(a>0\) on the standard \(A_1\) representation, the three
adjoint slopes are \(-2a,0,2a\), each of multiplicity one.
Hence \(2a\) is an integer.

The slopes on the full representation have the form
\[
  \tfrac12+\{-ma,-(m-2)a,\ldots,ma\}
             +\{b_j:j\text{ a weight of }W\}.
\]
For each \(j\) the lowest and highest slopes with second
coordinate \(b_j\) lie in \([0,1]\). Hence \(ma\leq1/2\),
and equality forces \(b_j=0\) for all \(j\).
If \(a=0\) then the intrinsic interval line is a nonzero
Galois-invariant subspace on which the slope functional vanishes,
contrary to Lemma~\ref{lem:frobtori}. Thus \(a>0\), and
integrality of \(2a\) forces \(a=1/2\) and \(m=1\).
The slope functional now vanishes on every difference of
weights of \(W\). Their span is the intrinsic complementary
hyperplane, which is nonzero because \(W\) is nontrivial.
This again contradicts Lemma~\ref{lem:frobtori}.
\end{proof}

In particular no abelian variety with trivial geometric
endomorphisms and odd dimension greater than one can have
an \(A_1\) tensor factor acting by its two-dimensional standard.
The complement has odd dimension and Lemma~\ref{lem:cartesian}
applies uniformly.

\section{Prime-dimensional group classification}\label{sec:prime}

We describe the connected group over an algebraic closure
of the coefficient field. The connected center acts by
scalars on each irreducible module. Since the connected
group is generated by its connected center and its derived
group, such a module stays irreducible on the derived group.
The Albert classification and its positive-characteristic
divisibilities \cite[Section~21]{mumford} leave
four possible geometric endomorphism algebras in the nonconstant
case of odd prime dimension \(g\). They are \(\Q\), a totally
real field of degree \(g\), an imaginary quadratic field, and a
definite quaternion algebra over \(\Q\). In type II, twice the
real center degree must divide \(g\), which is impossible.
In type III the center degree divides \(g\); equality gives
a maximal commutative subfield of degree \(2g\), hence CM.
In type IV the product of the real center degree and the Schur
index divides \(g\); equality gives CM, leaving an imaginary
quadratic field. In the quaternionic case the algebra is split
at every \(\ell\ne p\), since a module over a quaternion division
algebra over \(\Q_\ell\) has dimension divisible by four.
Reciprocity and definiteness give ramification exactly at \(p\)
and at the real place.

\subsection{Trivial endomorphisms}

The derived representation is absolutely irreducible and
symplectic of dimension \(2g\) by the endomorphism commutant.
If several simple factors occur, the dimensions of their
nontrivial representations must be \(2\) and \(g\), because
\(g\) is prime. The two-dimensional factor is ruled out by
Proposition~\ref{prop:a1}. For a single simple factor,
Tankeev's theorem \cite[Theorem~2]{tankeev} gives the standard
of \(\Sp_{2g}\), \(\Sym^{2g-1}\std_2\), or the \(14\)-dimensional
primitive third exterior power for \(\Sp_6\) when \(g=7\).
The symmetric power is again ruled out by
Proposition~\ref{prop:a1} with \(W\) trivial. Thus for
\(g\ne7\) the group is \(\Sp_{2g}\) on its standard.

\subsection{Real multiplication}

The real multiplication field has \(g\) embeddings. They
occur with equal multiplicity, by rationality of the
characteristic polynomial of a primitive element of the
field on \(H^1\). Each gives a two-dimensional block. The
Rosati involution is the identity on the field, so the
alternating pairing restricts nondegenerately to each block.
The endomorphism commutant makes the blocks irreducible and
pairwise nonisomorphic. Each derived projection is \(\SL_2\),
the connected semisimple group that acts irreducibly in
dimension two. A proper subdirect product of these simple
Lie algebras would identify two factors by a diagonal relation.
Their standard modules would be isomorphic on the derived
group and their connected central characters also agree.
Indeed, each character has square \(\mu\) and the character
group of a torus is torsion-free. This would make the full
modules isomorphic, contrary to the commutant. The derived
group is thus \(\SL_2^g\) on the sum of its standard modules.

\subsection{Imaginary quadratic multiplication}

Write \(E\) for the imaginary quadratic endomorphism field.
The two blocks \(V_+\) and \(V_-\) are irreducible and
nonisomorphic by the commutant. They are dual up to \(\mu\),
since Rosati acts by conjugation on \(E\). Thus both have rank
\(g\).

For a closed fiber Frobenius, the two block characteristic
polynomials are the two embeddings of one polynomial in
\(E[T]\), in both realizations. For a rational endomorphism
\(u\) of the fiber, the characteristic polynomial on \(H^1\)
is the degree polynomial \(\deg(T-u)\) \cite{waterhouse}.
To see the independence of realization, clear denominators
and evaluate at integers \(T\) for which \(T-u\) is an isogeny.
Its determinant on \(H^1\) equals its action on top
cohomology by the exterior algebra description. Hence both
realizations give the same polynomial. Apply the trace
statement to \(eP_x^j\) for \(e\in E\) and \(j\geq0\),
with \(P_x\) induced by the residue-field Frobenius
endomorphism. The nondegenerate trace pairing of \(E/\Q\)
recovers the \(E\)-linear traces from the rational traces,
and Newton's identities give the block polynomials. These
traces are also unchanged on the associated graded in
Section~\ref{sec:polytope}, since the absolute Frobenius and
the endomorphisms preserve the filtration. Write \(q_x=\#k_x\)
and let \(\delta\in E^\times\) be the determinant of Frobenius
on this \(E\)-block. It has archimedean absolute value
\(q_x^{g/2}\) in both embeddings and is a unit away from \(p\).

If \(p\) is nonsplit, the quotient \(\delta/\bar\delta\) is a unit
also above \(p\), since conjugation fixes the unique prime.
It is therefore a root of unity. At a maximal Frobenius
torus this value makes the determinant quotient trivial on
the torus and hence on the connected group. If
\(\chi_+,\chi_-\) are the scalar actions of the connected
center on the two blocks, then \(\chi_+^g=\chi_-^g\) and
therefore \(\chi_+=\chi_-\). A self-dual derived action on
one block would make the full modules isomorphic, contrary
to the commutant.

If \(p\) splits, the two idempotents of \(E\otimes\Q_p\)
define rational subisocrystals of \(M_x\) because they
commute with absolute Frobenius. Their slope sums are integers
by Lemma~\ref{lem:absfrob}(3). The connected monodromy and
its commutant agree after extension of coefficients in the
two realizations, so the same two blocks occur on the
crystalline side.
Suppose the derived action on one block is self-dual, hence
both are. In either block the \(g\) slopes are symmetric around
their mean \(s\), with \(gs\in\mathbb Z\). The slope \(s\)
occurs since \(g\) is odd. If \(0<s<1\), its reduced
denominator is \(g\), so it has multiplicity \(g\) in that
block. If \(s=0\) or \(1\), the same conclusion follows
from the bound \([0,1]\). Any embedding into
\(\overline{\Q}_p\) of the splitting field of the block
polynomial restricts to one of the two embeddings of \(E\)
and thus selects an isoclinic block. The ratios of its roots
are consequently units at every \(p\)-adic place. They
have absolute value one at every archimedean place and are
units away from \(p\). Kronecker's theorem would make every
such ratio a root of unity. At a maximal Frobenius torus
this would give zero for every within-block weight
difference, which contradicts the nontrivial derived action.
In the split case the determinant quotient is nontrivial
on the connected center. Its slope is the difference of
the two integral slope sums, which add to the odd integer
\(g\) by duality and hence differ.

In both cases the derived representation on \(V_+\) is
irreducible, non-self-dual, and of prime degree. It therefore
comes from just one simple factor. Tankeev's prime-degree
classification gives the standard representation of \(\SL_g\)
or its dual \cite[Theorem~2]{tankeev}. The other block is its
dual, and faithfulness identifies the full derived action with
\(\SL_g\) on their sum.

\subsection{Definite quaternionic multiplication}

By the commutant the representation is \(U\otimes W\), where
\(U\) is two-dimensional with trivial monodromy action and
the quaternion algebra acts as \(\End(U)\). The canonical
quaternion involution is adjunction for an alternating form
on \(U\). The polarization pairing is this form tensored with
a symmetric pairing on the irreducible module \(W\), with
similitude \(\mu\). Thus the derived representation is two
copies of the orthogonal module \(W\) of degree \(g\).
Its prime-degree possibilities are the vector of \(\SO_g\),
\(\Sym^{g-1}\std_2\),
and the seven-dimensional vector representation of \(G_2\)
when \(g=7\) \cite[Theorem~2]{tankeev}. If \(g>3\) and a
symmetric power occurs, a nonzero slope on its maximal torus
gives \(g\) distinct slopes of multiplicity two. There are only
three possible slopes of denominator at most two in
\([0,1]\). The full span of the weight differences is then
a nonzero, Galois-invariant line with slope zero at the chosen
place, contradicting Lemma~\ref{lem:frobtori}.
For \(g=3\) the symmetric square is the orthogonal vector
representation of \(\SO_3\). Thus for \(g\ne7\) the group is
\(\SO_g\) on two copies of its vector. The possibility of
nonminuscule weights in the quaternionic case was previously
noted by B\"ultel \cite[Proposition~2.12]{bultel}.

\begin{proposition}\label{prop:g2polygon}
In the quaternionic \(G_2\) case of Theorem~\ref{thm:prime}, the
generic Newton polygon is \(\{0^4,(1/2)^6,1^4\}\).
\end{proposition}

\begin{proof}
On a dense open constant Newton stratum choose a maximal
crystalline Frobenius torus. Up to the Weyl group the centered
slopes on the seven-dimensional vector are
\(0,\pm a,\pm b,\pm(a+b)\), with \(a\geq b\geq0\).
Each weight occurs twice in first cohomology and its slope
is shifted by \(1/2\). The adjoint is a rational subisocrystal
by Lemma~\ref{lem:absfrob}. Its slopes are two zero weights and
the pairs
\[
 \pm a,\ \pm b,\ \pm(a+b),\ \pm(a-b),\ \pm(2a+b),\ \pm(a+2b).
\]
If \(a>b>0\), the two least slopes are distinct, of multiplicity
two and less than \(1/2\), which is impossible. If \(a=b>0\),
the least slope has multiplicity two, so \(a=1/4\). The
adjoint slope \(3/4\) then has multiplicity two, which is
impossible on the rational adjoint isocrystal. If \(a>b=0\),
the largest positive adjoint slope is \(2a\) of multiplicity
one, so \(a=1/2\). Finally \(a=b=0\) would give slope zero on
the space of weight differences, contrary to
Lemma~\ref{lem:frobtori}. The remaining parameter gives the
claimed polygon.
\end{proof}

\section{Invariant classes}\label{sec:invariants}

The cohomology of \(A^n\) is the exterior algebra of
\(V_\ell^{\oplus n}\). Over a splitting field a Tate class
in degree \(2r\) is a derived-group invariant with connected
central character \(\mu^r\), before the Tate twist. In the
standard symplectic cases the tensor invariants are spanned
by products of pairings, within each block for a product
of symplectic groups \cite{weyl}. The central scalar on
each symplectic block has square \(\mu\). Thus the pairings
give Tate classes in degree two, which are divisor classes
by the divisor Tate theorem. The alternating projection
carries a product of pairings to the exterior product of
their alternating projections. This gives divisor
generation on every power in these cases.

For \(\SO_g\) on copies of its vector representation, the
tensor invariants are spanned by products of pairings and
\(g\)-slot determinants \cite{weyl}. In even degree the
number of determinant factors is even because \(g\) is odd.
The product of two such determinant tensors is a scalar
multiple of a Gram determinant of pairings, using the
nondegenerate symmetric form to identify the vector
representation with its dual. All even tensor invariants
are therefore spanned by products of pairings. On the
quaternionic block the central scalar again has square
\(\mu\), so the same argument applies to exterior invariants
on every power.

For \(\SL_g\) on the rank-\(g\) block and its dual, let
\(u,v\) be the numbers of slots of the two types. On \(A\)
itself one has \(0\leq u,v\leq g\). The center of \(\SL_g\)
forces \(g\mid u-v\), and \(u-v\) is even when \(u+v\) is
even. Hence \(u=v\). In balanced bidegree the
\(\SL_g\)-invariants are already invariants for the natural
action of \(\GL_g\) by standard plus dual, since the
additional scalar torus acts trivially. They are spanned
by products of evaluation pairings \cite{weyl}. These are
Tate pairings because \(\chi_+\chi_-=\mu\).
When \(p\) splits, equality of counts on every power
follows from the central characters. After twisting,
the central character for counts \(u,v\) is
\((\chi_+/\chi_-)^{(u-v)/2}\), and
\(\chi_+/\chi_-\) is nontrivial by Section~\ref{sec:prime}.

The count on a single \(A\) is essential in the nonsplit
case. For example, on \(A^2\) the product of the
determinant lines of the two copies of \(V_+\) gives a Tate
class after the twist by \(g\), because
\(\chi_+=\chi_-\) and \(\chi_+^2=\mu\). Its bidegree is
\((2g,0)\), whereas every product of Tate divisors has
balanced bidegree.

In dimension seven the remaining trivial-endomorphism case is
\(\Sp_6\) on \(W=\bigwedge^3_0\std_6\), with its alternating
form. In this case \(\dim(\bigwedge^{2r}W)^{\Sp_6}=1\) for all
\(0\leq r\leq 7\). Here is the weight computation in degrees
at most six, which suffice by hard Lefschetz. The weights are
the eight vectors \((\pm1,\pm1,\pm1)\) and the six \(\pm e_i\),
each with multiplicity one. Put \(\rho=(3,2,1)\) and denote by
\(c_{k,v}\) the coefficient of \(t^k X^v\) in
\(\prod_{w\text{ weight}}(1+tX^w)\). Multiplying by the Weyl
denominator gives the trivial multiplicity as
\(\sum_{s} \det(s)c_{k,\rho-s\rho}\), summed over the signed
permutations of the three coordinates. The separate sums are
\[
\begin{array}{c|rrrr}
k & 0 & 2 & 4 & 6\\ \hline
\det(s)=1 & 1 & 10 & 74 & 201\\
\det(s)=-1 & 0 & 9 & 73 & 200
\end{array}
\]
These entries follow by multiplying the fourteen displayed
weight factors, or by updating \(c_{k,v}\) by
\(c_{k-1,v-w}\) for each successive weight \(w\), starting with
\(c_{0,0}=1\) and updating in decreasing order of \(k\).
Hence the powers of the polarization span all Tate classes
on \(A\) in this case. Finally, taking algebraic group
invariants commutes with scalar extension. The image of
the rational divisor products extends to the span of the
divisor products over the splitting field. Equality of these
spaces over the splitting field thus gives equality over
\(\Q_\ell\). This finishes the proof of Theorem~\ref{thm:prime}.

\begin{proposition}\label{prop:c3polygon}
If the \(\Sp_6\) representation \(\bigwedge^3_0\std_6\) occurs
in dimension seven, the generic Newton polygon is one of
\[
 \{0^5,(1/2)^4,1^5\},\qquad \{0,(1/3)^6,(2/3)^6,1\}.
\]
\end{proposition}

\begin{proof}
Choose a maximal crystalline Frobenius torus on the open Newton
stratum. Let \(a\geq b\geq c\geq0\) be the parameters on its
three coordinates, with \(a+b+c\leq1/2\) by the weight hull.
The adjoint roots are \(\pm2e_i\) and \(\pm e_i\pm e_j\) for
\(i<j\). Their slope multiplicities satisfy
Lemma~\ref{lem:absfrob}. When \(a>b\), the highest adjoint
slope \(2a\) has multiplicity one. It is a positive integer
at most one, so \(a=1/2\) and \(b=c=0\). This gives the
first polygon.
When \(a=b>c\), the highest adjoint slope \(2a\) has multiplicity
three. Since \(2a\leq1/2\), this forces \(a=b=1/6\). If \(c>0\),
the least first-cohomology slope is simple and therefore zero,
forcing \(c=1/6\). If \(c=0\), the least slope is \(1/6\) of
multiplicity two. Both cases are impossible. When \(a=b=c>0\),
the least slope is simple, forcing \(a=1/6\) and giving the second
polygon. All three parameters cannot vanish, by
Lemma~\ref{lem:frobtori} applied to the whole span of weight
differences.
\end{proof}

\section{Two composite dimensions}

\begin{corollary}\label{cor:composite}
Let \(\End^0(A_{\overline K})=\Q\). If \(\dim A=6\) or \(9\),
the connected derived monodromy is the full symplectic group
in the standard representation. The Tate ring of every
power of \(A\) is generated by divisors.
\end{corollary}

\begin{proof}
Here \(A\) is geometrically simple by Poincar\'e reducibility.
The endomorphism hypothesis also excludes CM type, so the
Frobenius test applies.
First suppose the derived Lie algebra is simple. For the
classical ranks other than \(A_1\), the additional nontrivial
irreducible dimensions at most \(18\), omitting the defining
module and its dual, are
\[
\begin{array}{c|l@{\qquad}c|l}
\text{type}&\text{dimensions}&\text{type}&\text{dimensions}\\ \hline
A_2 & 6,8,10,15 & B_3 & 8\\
A_3 & 6,10,15 & B_4 & 16\\
A_4 & 10,15 & C_2 & 5,10,14,16\\
A_5 & 15 & C_3 & 14\\
D_4 & 8 & D_5 & 16
\end{array}
\]
For completeness, the entries are obtained from
\(\dim V_\lambda=\prod_{\alpha>0}
\langle\lambda+\rho,\alpha^\vee\rangle/
\langle\rho,\alpha^\vee\rangle\) \cite{fh}.
Starting at \(\lambda=0\), add fundamental weights one at
a time and discard a branch once the dimension exceeds
\(18\), since each factor of the dimension formula is
nondecreasing in the fundamental-weight coefficients.
The ranks to check are \(A_2,\ldots,A_{17}\),
\(B_3,\ldots,B_8\), \(C_2,\ldots,C_9\) and \(D_4,\ldots,D_9\).
In higher ranks even the least-dimensional nontrivial
fundamental module exceeds the bound. The exceptional
small modules are the \(7\)- and \(14\)-dimensional
modules of \(G_2\). The defining modules of type \(A\)
in degrees \(12,18\) are non-self-dual and those of type
\(D\) are orthogonal. Thus the simple symplectic cases
of either degree are the corresponding symplectic
standard module and a symmetric power of \(\std_2\).
Proposition~\ref{prop:a1} excludes the latter.

For a semisimple Lie algebra the irreducible module is an
external tensor product, and self-duality requires each
factor to be self-dual. In degree \(12\) the possibilities
for the sizes of the simple factors are \(2,6\), \(3,4\)
and \(2,2,3\). In sizes \(2,2,3\) the
two degree-two factors are alternating and the degree-three
factor is orthogonal, giving an orthogonal representation.
In sizes \(3,4\) the degree-three factor is the symmetric square
of \(\std_2\), and its interval is intrinsic because \(3\nmid4\).
In sizes \(2,6\), the irreducible orthogonal degree-six factor
is the vector of \(\SO_6\). Its weight hull is an octahedron.
In the product of the interval and this octahedron the interval
edges are exactly those belonging to no triangular face. They
determine the interval direction, and their midpoints determine
the complementary hyperplane. Proposition~\ref{prop:a1}\ applies.

For degree \(18\), any degree-two factor is excluded because
its complement has odd dimension. The other possible tensor
sizes are \(3,6\), with the symmetric-square factor of degree
three and a symplectic degree-six factor. The table gives
\(\Sp_6\) on its standard as the only simple symplectic
option in degree six outside \(A_1\), since the self-dual
degree-six module of type \(A_3\) is orthogonal. For the
standard of \(\Sp_6\) use the octahedron as in degree \(12\).
For a fifth symmetric power of \(\std_2\), the weight hull
is a rectangle with three points on each edge in one
direction and six on each edge in the other direction.
These counts distinguish the directions. The same
proposition excludes both tensor types. The assertion
about powers follows from the symplectic invariant argument.
\end{proof}

\section*{AI use disclosure}

OpenAI's ChatGPT was used to explore proof strategies, assist
with checking arguments and the weight calculations, search
and compare the literature, and draft and revise the
\LaTeX{} manuscript.

\end{document}